\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array,enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\om}{\omega}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newcommand{\tp}{^{\top}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\cc}[1]{\overline{#1}}
\newcommand{\W}{\mathcal W}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\divv}{div}
\title{Imitation dynamics: an evolutionarily stable strategy need not be globally stable}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In imitation dynamics, players of a symmetric game with $n$ strategies copy others at rates that depend on payoffs through an increasing function $f$. For affine $f$ this is the replicator equation, and there an interior evolutionarily stable strategy (ESS) is always globally stable. A survey from 2003 lists as an open problem whether this remains true for convex $f$.

For $n\ge4$ the answer is no. For every $f$ that is five times continuously differentiable, has $f'>0$ and is not affine, and for every $n\ge4$, there is a game with an interior ESS and a periodic orbit in the interior. The diagonal entries of the payoff matrix can be chosen equal. This includes $f(u)=e^u$.

For $n=3$, convex and continuously differentiable $f$ with $f'>0$, and equal diagonal entries of the payoff matrix, an interior ESS is globally stable.

For $n=3$ and all payoff matrices, every interior ESS is globally stable if and only if $f$ is affine or $f(u)=\alpha+\gamma e^{ku}$ with $\gamma,k>0$. Here $f$ is again five times continuously differentiable with $f'>0$.

The periodic orbits come from a subcritical Hopf bifurcation at the edge of the ESS condition. They are small and unstable, and the first Lyapunov coefficient is given in closed form.
\end{abstract}

\section{Introduction}

A population plays a symmetric game with $n$ strategies and payoff matrix $A=(a_{ij})$. The state $x$ lists the frequencies of the strategies, so $x_i\ge0$ and $\sum_ix_i=1$, and the payoffs are $a(x)=Ax$. Players imitate others at rates that depend on payoffs through an increasing function $f$:
\begin{equation}\label{I}
x_i'=x_i\Bigl[f(a_i(x))-\sum_jx_jf(a_j(x))\Bigr],\qquad i=1,\dots,n .
\end{equation}
For affine $f$ this is the replicator equation, up to a constant change of speed.

An \emph{interior evolutionarily stable strategy} (ESS) is a point $p$ with all $p_i>0$, equal payoffs $(Ap)_i$, and
\begin{equation}\label{ess}
z\tp Az<0\qquad\text{for every }z\ne0\text{ with }\sum_iz_i=0 .
\end{equation}
It is \emph{globally stable} if it is stable and every orbit that starts with all strategies present converges to $p$. For the replicator equation this always holds.

\paragraph{The question.} In the survey \cite{hs} the following is listed as an open problem from \cite{h}: are interior ESS globally stable for \eqref{I} with convex $f$? It is stated there that this holds for $n=3$, and that there are counterexamples for every nonconvex $f$. A game with an interior ESS in the sense above is a strictly contractive game with an interior equilibrium. In the handbook chapter \cite[Section 13.7.5.1]{s} it is called an open question whether global convergence in contractive games can be proved for imitative dynamics other than the replicator dynamic. Theorem \ref{thm:four} gives a negative answer for the family \eqref{I}.

\paragraph{Results.} Throughout, $f$ maps the real line to itself and $f'>0$.

\begin{theorem}[$n\ge4$]\label{thm:four}
Let $f$ be five times continuously differentiable and not affine. For every $n\ge4$ there is a matrix $A$ with an interior ESS for which \eqref{I} has a periodic orbit in the interior. All diagonal entries of $A$ can be chosen equal.
\end{theorem}

This includes convex functions such as $f(u)=e^u$. So for $n\ge4$, among these $f$ only the affine ones, that is, the replicator equation, make every interior ESS globally stable.

\begin{theorem}[$n=3$, equal diagonal entries]\label{thm:diag}
Let $n=3$, let $f$ be continuously differentiable and convex, and let $a_{11}=a_{22}=a_{33}$. Then an interior ESS is globally stable.
\end{theorem}

\begin{theorem}[$n=3$, all matrices]\label{thm:three}
Let $f$ be five times continuously differentiable. Every interior ESS of every $3\times3$ game is globally stable for \eqref{I} if and only if $f$ is affine or $f(u)=\alpha+\gamma e^{ku}$ with $\gamma,k>0$.
\end{theorem}

\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}*{3}{>{\raggedright\arraybackslash}p{4.9cm}}@{}}
\hline
Is every interior ESS globally stable? & before & here\\
\hline
$n\ge4$, $f$ convex, not affine & open \cite{hs,s} & no ($f$ five times continuously differentiable)\\
$n=3$, $f$ convex, equal diagonal entries & yes; stated in \cite{hs} for $n=3$ without a condition on $A$ & yes, with proof\\
$n=3$, all matrices & & exactly for $f$ affine or $\alpha+\gamma e^{ku}$ with $\gamma,k>0$\\
\hline
\end{tabular}
\end{center}

Theorem \ref{thm:three} shows that for $n=3$ some normalization of $A$ matters. Adding a constant to a column of $A$ changes neither the ESS nor the replicator equation, but it does change \eqref{I}, unless $f$ is affine or exponential.

\paragraph{Method.} At the edge of condition \eqref{ess} the equilibrium can have a pair of imaginary eigenvalues. We compute the sign of the first Lyapunov coefficient there in closed form (Section \ref{sec:normal}). Where it is positive, a subcritical Hopf bifurcation produces an unstable periodic orbit around a stable ESS. Sections \ref{sec:four} to \ref{sec:three} contain the proofs of the theorems, and Section \ref{sec:five} a computed example with $n=5$ far from this limit.

\section{The degenerate equilibrium}\label{sec:normal}

\subsection{Setting}

Let $n\in\{3,4\}$, let $p$ be a point with all $p_i>0$ and $\sum_ip_i=1$, and let $P=\diag(p)$. We write $\ip gh=\sum_ip_ig_ih_i$ for real vectors, $\1=(1,\dots,1)\tp$, and $\1^\perp$ for the space of all $g$ with $\ip\1g=0$. Products, powers and absolute values of vectors are taken entrywise. Let
\begin{equation}\label{A}
A=v\,\1\1\tp+K+\1c\tp,\qquad c\cdot p=0,\quad Kp=0,\quad p\tp K=0,
\end{equation}
with a real number $v$, and let $T=KP$. Since $\ip\1{Tg}=p\tp KPg=0$, $T$ maps into $\1^\perp$, and we let it act on $\1^\perp$. We assume that there are orthogonal vectors $h_1,h_2\in\1^\perp$ of equal norm and a number $\om>0$ such that
\begin{equation}\label{TU}
TU=i\om U,\qquad U=h_1+ih_2 .
\end{equation}
Let $\Pi$ be the plane spanned by $h_1,h_2$. On $\Pi$ the operator $T$ is skew. For $n=3$ we have $\Pi=\1^\perp$. For $n=4$ we assume in addition $Th_3=-\nu h_3$ with $\nu>0$ and $h_3\ne0$ orthogonal to $\1$ and $\Pi$. Then $\ip\zeta{T\zeta}\le0$ on $\1^\perp$, with equality exactly on $\Pi$. So $p$ is not an ESS, but it is a limit of games with an ESS at $p$, see Lemma \ref{lem:A}.

Let $f$ be five times continuously differentiable and
\[ \beta(u)=\frac{f''(u)}{f'(u)},\qquad \beta=\beta(v),\quad \beta'=\beta'(v),\quad \vartheta=\frac{f'''(v)}{f'(v)} . \]

\subsection{Reduction}

Put $b=K(x-p)$ and $s=c\cdot x=c\cdot(x-p)$. By \eqref{A}, $a_i=v+s+b_i$. We subtract $f(v+s)$ from every $f(a_i)$, which does not change \eqref{I}, and divide the right side by $f'(v+s)>0$, which changes the speed but not the orbits. Then \eqref{I} becomes
\begin{equation}\label{g}
x_i'=x_i\Bigl[g_i-\sum_jx_jg_j\Bigr],\qquad g_i=b_i+\tfrac12\beta(v+s)\,b_i^2+\tfrac16\vartheta\,b_i^3+O(|x-p|^4).
\end{equation}
The rest of this section uses this rescaled time. The right side of \eqref{g} is four times continuously differentiable. Let
\[ H(x)=\sum_ip_i\ln\frac{p_i}{x_i} . \]
Along \eqref{g}, $H'=-\sum_ip_i\bigl(g_i-\sum_jx_jg_j\bigr)=\sum_i(x_i-p_i)g_i$. Now write $x=p(1+\zeta)$ with $\zeta\in\1^\perp$. Then $b=KP\zeta=T\zeta$ and $s=c\cdot P\zeta$, and
\begin{equation}\label{Hzeta}
\zeta'=(1+\zeta)\bigl(g-\ip{\1+\zeta}g\,\1\bigr),\qquad H'=\ip\zeta g,\qquad H=\tfrac12\ip\zeta\zeta+O(|\zeta|^3).
\end{equation}
The leading part of $H'$ is
\begin{equation}\label{lead}
\ip\zeta{T\zeta}=-\nu\,\frac{\ip\zeta{h_3}^2}{\ip{h_3}{h_3}}\quad(n=4),\qquad \ip\zeta{T\zeta}=0\quad(n=3).
\end{equation}

\subsection{Expansion}

Let $\W$ be a centre manifold of $p$, of class $C^4$. For $n=3$ it is the whole interior of the simplex. Consider solutions on $\W$ of small amplitude $\eta$,
\begin{equation}\label{exp}
\zeta=\eta u+\eta^2\xi+O(\eta^3)\qquad\text{uniformly for }0\le t\le2\pi/\om .
\end{equation}
At order $\eta$, \eqref{Hzeta} gives $u'=Tu$, since $\ip\1{Tu}=0$. As $\W$ is tangent to $\Pi$, we can take
\begin{equation}\label{u}
u=\re\bigl(Ue^{i\om t}\bigr).
\end{equation}
At order $\eta^2$ we have $g=T\xi+\frac\beta2(Tu)^2$, and the factor $1+\zeta$ contributes $u\,Tu$. Hence
\begin{equation}\label{xi}
\xi'=T\xi+u\,Tu+\tfrac\beta2(Tu)^2-(\text{multiple of }\1),
\end{equation}
where the multiple of $\1$ makes the right side an element of $\1^\perp$.

The forcing in \eqref{xi} has only the harmonics $0$ and $2$, that is, it is a combination of $1$, $\cos2\om t$ and $\sin2\om t$. On $\Pi$ the eigenvalues of $T$ are $\pm i\om$, so there is a unique solution $\xi_\Pi$ on $\Pi$ with only these harmonics. Any other solution differs from it by a solution of the homogeneous equation, which is fixed by the initial value. The manifold $\W$ is a graph over $\Pi$, so the $\Pi$-component of $\zeta(0)$ can be chosen freely, and we choose it as $\eta u(0)+\eta^2\xi_\Pi(0)$. The $h_3$-component of $\zeta$ on $\W$ is a function of the $\Pi$-component that starts with quadratic terms. So the $h_3$-component of $\xi$ is a quadratic function of $u$, and it has only the harmonics $0$ and $2$ too. Therefore $\xi$ is the $2\pi/\om$-periodic solution of \eqref{xi}, and it has only the harmonics $0$ and $2$.

Now insert \eqref{exp} into $H'=\ip\zeta g$. By \eqref{lead}, the term $\ip\zeta{T\zeta}$ equals $\eta^4\ip\xi{T\xi}+O(\eta^5)$, since the $h_3$-component of $u$ is zero and $T$ is skew on $\Pi$. The other terms of \eqref{g} give the part of order $\eta^3$, which is $\frac\beta2\ip u{(Tu)^2}$. It has only odd harmonics, so its mean over a period is $0$. With $\beta(v+s)=\beta+\beta's+O(s^2)$ and $s=\eta\,c\cdot Pu+O(\eta^2)$, the part of order $\eta^4$ is
\begin{equation}\label{Q4}
Q_4=\ip\xi{T\xi}+\tfrac\beta2\ip\xi{(Tu)^2}+\beta\ip{u\,Tu}{T\xi}+\tfrac{\beta'}2(c\cdot Pu)\ip u{(Tu)^2}+\tfrac\vartheta6\ip u{(Tu)^3}.
\end{equation}
The last term has mean zero: entrywise $u_i=R_i\cos\varphi_i$ and $(Tu)_i=u_i'=-\om R_i\sin\varphi_i$ with $\varphi_i=\om t+\text{const}$, and $\cos\varphi\sin^3\varphi$ has mean $0$. The vector $c$ enters only in the fourth term, because $\xi$ does not depend on $c$.

\subsection{The mean of \texorpdfstring{$Q_4$}{Q4}}

Let $w=U^2$, entrywise. Since $h_1,h_2$ are orthogonal of equal norm, $\sum_jp_jU_j^2=0$. So $w$ lies in the complexification of $\1^\perp$. With the Hermitian product $(g,h)=\sum_jp_jg_j\cc{h_j}$ and
\[ N=\sum_jp_j|U_j|^2=2\ip{h_1}{h_1}, \]
the vectors $U/\sqrt N$, $\cc U/\sqrt N$ and, for $n=4$, $h_3/|h_3|$ form an orthonormal basis of this space. They are eigenvectors of $T$ with eigenvalues $i\om$, $-i\om$, $-\nu$. Let $w_+,w_-,w_3$ be the components of $w$ in this basis, with $w_3=0$ for $n=3$. Then
\begin{equation}\label{wpm}
|w_+|^2=\frac1N\Bigl|\sum_jp_jU_j|U_j|^2\Bigr|^2,\quad |w_-|^2=\frac1N\Bigl|\sum_jp_jU_j^3\Bigr|^2,\quad |w_+|^2+|w_-|^2+|w_3|^2=\sum_jp_j|U_j|^4 .
\end{equation}
From \eqref{u}, $Tu=u'$ and $u\,Tu=\frac12(u^2)'$,
\begin{equation}\label{harm}
\begin{aligned}
u^2&=\tfrac12|U|^2+\tfrac12\re\bigl(we^{2i\om t}\bigr),\\
(Tu)^2&=\tfrac{\om^2}2|U|^2-\tfrac{\om^2}2\re\bigl(we^{2i\om t}\bigr),\\
u\,Tu&=\tfrac12\re\bigl(i\om we^{2i\om t}\bigr).
\end{aligned}
\end{equation}
The means of the first three terms of \eqref{Q4} split into contributions of harmonic $0$ and of harmonic $2$.

\paragraph{Harmonic 0.} By \eqref{harm} the constant part of the forcing in \eqref{xi} is $\beta\phi$ modulo $\1$, where $\phi=\frac{\om^2}4|U|^2$. The constant part $\xi_0$ of $\xi$ satisfies $T\xi_0+\beta\phi=0$ modulo $\1$. The function $u\,Tu$ has no constant part, so the contribution to the mean of \eqref{Q4} is $\ip{\xi_0}{T\xi_0}+\beta\ip{\xi_0}\phi$. On $\Pi$ we have $\xi_0=-\beta T^{-1}\phi$, and both terms vanish because $T$ and $T^{-1}$ are skew on $\Pi$. On $h_3$, let $\phi_3$ be the component of $\phi$ along $h_3/|h_3|$. The component of $\xi_0$ is $\beta\phi_3/\nu$, and the two terms are $-\nu(\beta\phi_3/\nu)^2$ and $\beta(\beta\phi_3/\nu)\phi_3$, with sum $0$. So harmonic $0$ contributes nothing.

\paragraph{Harmonic 2.} By \eqref{harm} the second harmonic of the forcing is $\re\bigl[\bigl(\frac{i\om}2-\frac{\beta\om^2}4\bigr)we^{2i\om t}\bigr]$. Let $\tau$ be an eigenvalue of $T$, let $w_\tau$ be the component of $w$ along the corresponding basis vector, and write the second harmonic of $\xi$ as $\re(\hat\xi e^{2i\om t})$. Then \eqref{xi} gives the component
\begin{equation}\label{xihat}
\hat\xi_\tau=\Bigl(\frac{i\om}2-\frac{\beta\om^2}4\Bigr)\frac{w_\tau}{2i\om-\tau}.
\end{equation}
The mean of $\re(Xe^{2i\om t})\re(Ye^{2i\om t})$ is $\frac12\re(X\cc Y)$. So the contributions of this eigenvector to the means of the first three terms of \eqref{Q4} are
\begin{equation}\label{three}
\tfrac12\re(\tau)|\hat\xi_\tau|^2,\qquad -\tfrac{\beta\om^2}8\re(\hat\xi_\tau\cc{w_\tau}),\qquad \tfrac{\beta\om}4\re(-i\tau\,\hat\xi_\tau\cc{w_\tau}).
\end{equation}

\emph{Case $\tau=i\mu$ with $\mu=\pm\om$.} The first term is $0$ and the third is $\frac{\beta\om\mu}4\re(\hat\xi_\tau\cc{w_\tau})$. By \eqref{xihat},
\[ \hat\xi_\tau=\frac{w_\tau}{2\om-\mu}\Bigl(\frac\om2+\frac{i\beta\om^2}4\Bigr),\qquad \re(\hat\xi_\tau\cc{w_\tau})=\frac{\om|w_\tau|^2}{2(2\om-\mu)} . \]
The sum of \eqref{three} is
\[ \frac{\beta\om}8(2\mu-\om)\cdot\frac{\om|w_\tau|^2}{2(2\om-\mu)}=\frac{\beta\om^2(2\mu-\om)}{16(2\om-\mu)}|w_\tau|^2 . \]
This is $+\frac{\beta\om^2}{16}|w_+|^2$ for $\mu=\om$ and $-\frac{\beta\om^2}{16}|w_-|^2$ for $\mu=-\om$.

\emph{Case $\tau=-\nu$.} Let $D=\nu^2+4\om^2$. Then $\hat\xi_\tau=\bigl(\frac{i\om}2-\frac{\beta\om^2}4\bigr)(\nu-2i\om)w_3/D$, so
\begin{align*}
D\re(\hat\xi_\tau\cc{w_3})&=\Bigl(\om^2-\frac{\beta\om^2\nu}4\Bigr)|w_3|^2,\\
D\im(\hat\xi_\tau\cc{w_3})&=\Bigl(\frac{\om\nu}2+\frac{\beta\om^3}2\Bigr)|w_3|^2,\\
D|\hat\xi_\tau|^2&=\Bigl(\frac{\om^2}4+\frac{\beta^2\om^4}{16}\Bigr)|w_3|^2 .
\end{align*}
The terms in \eqref{three} are $-\frac\nu2|\hat\xi_\tau|^2$, $-\frac{\beta\om^2}8\re(\hat\xi_\tau\cc{w_3})$ and $-\frac{\beta\om\nu}4\im(\hat\xi_\tau\cc{w_3})$. Their sum is $|w_3|^2/D$ times
\begin{multline*}
-\frac{\nu\om^2}8-\frac{\beta^2\om^4\nu}{32}-\frac{\beta\om^4}8+\frac{\beta^2\om^4\nu}{32}-\frac{\beta\om^2\nu^2}8-\frac{\beta^2\om^4\nu}8\\
=-\frac{\om^2}8\bigl[\beta(\om^2+\nu^2)+\nu(1+\beta^2\om^2)\bigr].
\end{multline*}

\paragraph{The term with $c$.} Let $y=U_je^{i\om t}$ for a fixed $j$. Then $u_j=\frac12(y+\cc y)$ and $u_j'/\om=\frac i2(y-\cc y)$, so
\[ u_j\Bigl(\frac{u_j'}\om\Bigr)^2=-\frac18(y+\cc y)(y-\cc y)^2=-\frac18\bigl(y^3-y^2\cc y-y\cc y^2+\cc y^3\bigr). \]
Its first harmonic is $\frac14\re(y|y|^2)$. Hence the first harmonic of $\ip u{(Tu)^2}$ is
\[ \frac{\om^2}4\re\bigl(\chi e^{i\om t}\bigr),\qquad \chi=\sum_jp_jU_j|U_j|^2 . \]
With $c\cdot Pu=\re(\sigma e^{i\om t})$, $\sigma=\sum_jc_jp_jU_j$, the fourth term of \eqref{Q4} has mean $\frac{\beta'}2\cdot\frac12\cdot\frac{\om^2}4\re(\sigma\cc\chi)$.

\paragraph{Result.} The mean of $Q_4$ over a period is
\begin{equation}\label{M}
\Lambda=\frac{\beta\om^2}{16}\bigl(|w_+|^2-|w_-|^2\bigr)-\frac{\om^2|w_3|^2\bigl[\beta(\om^2+\nu^2)+\nu(1+\beta^2\om^2)\bigr]}{8(\nu^2+4\om^2)}+\frac{\beta'\om^2}{16}\re(\sigma\cc\chi),
\end{equation}
where the middle term is absent for $n=3$.

\subsection{Consequence}

\begin{lemma}\label{lem:A}
Let $A$ be as in \eqref{A} and \eqref{TU} with $\Lambda>0$. Let $c_\eps$ depend smoothly on $\eps$ with $c_0=c$ and $c_\eps\cdot p=0$, and let
\[ A_\eps=v\,\1\1\tp+K_\eps+\1c_\eps\tp,\qquad K_\eps=K-\eps\,(P^{-1}-\1\1\tp) . \]
Then for all small $\eps>0$ the point $p$ is an interior ESS of $A_\eps$, and \eqref{I} has a hyperbolic, unstable periodic orbit in the interior.
\end{lemma}

\begin{proof}
\emph{Sign of the Lyapunov coefficient at $\eps=0$.} On $\W$ there are polar coordinates $(\rho,\theta)$ with
\[ \rho'=\ell\rho^3+O(\rho^4),\qquad \theta'=\om+O(\rho^2), \]
in which $\zeta=\rho\re(Ue^{i\theta})+O(\rho^2)$. This is the normal form of a planar field of class $C^4$ with eigenvalues $\pm i\om$. By \eqref{Hzeta} and $\ip uu=\ip{h_1}{h_1}=N/2$,
\[ H=\tfrac N4\rho^2+\rho^3H_3(\theta)+\rho^4H_4(\theta)+o(\rho^4) \]
with smooth periodic functions $H_3,H_4$. Take the solution \eqref{exp}, for which $\rho(0)=\eta+O(\eta^2)$. Over the time $2\pi/\om$ the radius changes by $O(\eta^3)$ and the angle returns up to $O(\eta^2)$. So the terms with $H_3$ and $H_4$ change by $O(\eta^5)$, and $H$ changes by $\frac N2\ell\eta^4\cdot\frac{2\pi}\om+o(\eta^4)$. On the other hand, the integral of $H'$ is $\eta^4\frac{2\pi}\om\Lambda+O(\eta^5)$. Hence $\ell=2\Lambda/N>0$.

\emph{ESS for $\eps>0$.} We have $K_\eps p=0$ and $p\tp K_\eps=0$, so all payoffs at $p$ are equal to $v$. On $\1^\perp$, $K_\eps P=T-\eps$. For $z=P\zeta\ne0$ with $\sum_iz_i=0$ the terms with $v$ and $c_\eps$ drop out, and
\[ z\tp A_\eps z=\ip\zeta{(T-\eps)\zeta}\le-\eps\ip\zeta\zeta<0 . \]

\emph{Bifurcation.} The reduction to \eqref{g} applies to $A_\eps$ as well. The linearization of \eqref{g} at $p$ is $\zeta'=(T-\eps)\zeta$, whatever $c_\eps$ is. Its eigenvalues are $-\eps\pm i\om$ and, for $n=4$, $-\nu-\eps$. The critical pair crosses the imaginary axis with speed $-1$ in $\eps$, and the other eigenvalue stays negative. By the Andronov-Hopf theorem with $\ell>0$, for all small $\eps>0$ there is a small, hyperbolic and unstable periodic orbit around the stable point $p$. Being small, it lies in the interior. The systems \eqref{g} and \eqref{I} have the same orbits, and a positive change of speed does not affect hyperbolicity.
\end{proof}

\section{Proof of Theorem \ref{thm:four}}\label{sec:four}

Since $f$ is not affine, $f''(v)\ne0$ for some $v$. We first treat the two signs of $f''(v)$ with $4$ and $3$ strategies, and then add strategies.

\paragraph{Four strategies, $f''(v)>0$.} Let $p=\frac1{18}(1,1,8,8)$ and
\[ h_1=(24,24,-3,-3),\qquad h_2=(16,-16,7,-7),\qquad h_3=(7,-7,-2,2). \]
These vectors and $\1$ are pairwise orthogonal for $\ip\cdot\cdot$, with $\ip{h_1}{h_1}=\ip{h_2}{h_2}=72$ and $\ip{h_3}{h_3}=9$, so $N=144$. Let $\om,\nu>0$ and
\[ K=\frac\om{72}\bigl(h_1h_2\tp-h_2h_1\tp\bigr)-\frac\nu9h_3h_3\tp . \]
Then $Kp=0$ and $p\tp K=0$. Further $Th_1=-\om h_2$, $Th_2=\om h_1$ and $Th_3=-\nu h_3$, so \eqref{TU} holds. For $U=h_1+ih_2$ we get
\[ \sum_jp_jU_j|U_j|^2=2064,\qquad \sum_jp_jU_j^3=-144,\qquad \sum_jp_j|U_j|^4=79904, \]
and by \eqref{wpm}, $|w_+|^2=29584$, $|w_-|^2=144$, $|w_3|^2=50176$. If $\nu\to0$ and $c\to0$, then \eqref{M} tends to
\begin{equation}\label{272}
\frac{\beta\om^2}{32}\bigl(2|w_+|^2-2|w_-|^2-|w_3|^2\bigr)=\frac{\beta\om^2}{32}\cdot8704=272\,\beta\om^2>0 .
\end{equation}

\emph{Equal diagonal entries.} The $j$th diagonal entry of $A_\eps$ in Lemma \ref{lem:A} is $v+(K_\eps)_{jj}+(c_\eps)_j$. The skew part of $K$ has zero diagonal, so $(K_\eps)_{jj}=O(\nu+\eps)$. Take
\[ (c_\eps)_j=-(K_\eps)_{jj}+\sum_ip_i(K_\eps)_{ii} . \]
Then $c_\eps\cdot p=0$, the diagonal of $A_\eps$ is constant, and $c_\eps$ is affine in $\eps$. At $\eps=0$ we have $c_0=O(\nu)$, so the last term in \eqref{M} is $O(\nu)$. By \eqref{272} we can fix a small $\nu$ with $\Lambda>0$ and apply Lemma \ref{lem:A}.

For $f(u)=e^u$, $v=0$, $\om=1$ and $c=0$ the value $\nu=1/20$ is small enough: here $\beta=1$ and $\beta'=0$, and $\Lambda=1840-6272\cdot(1.05)^2/4.0025>112$. As $\beta'=0$, the choice of $c$ does not matter.

\paragraph{Three strategies, $f''(v)<0$.} Let $p=(\frac13,\frac13,\frac13)$, $c_\eps=0$ and
\begin{equation}\label{rps}
K=\begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}.
\end{equation}
With $\varrho=e^{2\pi i/3}$ and $U=(1,\varrho,\varrho^2)$ we have $KU=(\varrho-\varrho^2)U=i\sqrt3\,U$, so \eqref{TU} holds with $\om=1/\sqrt3$. Here $N=1$, $\sum_jp_jU_j|U_j|^2=0$ and $\sum_jp_jU_j^3=1$. So $w_+=0$, $|w_-|^2=1$ and
\[ \Lambda=-\frac{\beta\om^2}{16}>0 . \]
Lemma \ref{lem:A} applies. The diagonal entries of $K_\eps$ are all $-2\eps$, so those of $A_\eps$ are equal.

\paragraph{More strategies.} Let $B$ be an $r\times r$ game from the two cases above, with an interior ESS $p$, equal diagonal entries and a hyperbolic periodic orbit in the interior. Let $n\ge r$ and $q=n-r+1$. We replace strategy $r$ by $q$ copies with frequencies $y_1,\dots,y_q$ and mean $\bar y$. Let $X=(x_1,\dots,x_{r-1},y_1+\dots+y_q)$ be the vector of aggregated frequencies. For $\delta>0$ let
\[ \text{strategy }i<r\text{ have payoff }(BX)_i,\qquad \text{copy }j\text{ have payoff }(BX)_r-\delta(y_j-\bar y) . \]
These payoffs are linear in the state, so they define an $n\times n$ matrix.

\emph{ESS.} Consider a vector $z\ne0$ with sum $0$, with entries $\kappa_1,\dots,\kappa_q$ at the copies and mean $\bar\kappa$ of these entries. Let $Z$ be its aggregated vector, which also has sum $0$. The quadratic form is
\[ Z\tp BZ-\delta\sum_{j=1}^q(\kappa_j-\bar\kappa)^2 . \]
If $Z\ne0$, the first term is negative. If $Z=0$, then $\bar\kappa=0$ and $\kappa\ne0$, and the second term is negative. So \eqref{ess} holds. The point at which $p_r$ is split equally among the copies has equal payoffs. It is an interior ESS.

\emph{Periodic orbit.} The set $y_1=\dots=y_q$ is invariant, since the copies have equal payoffs there, and the dynamics of $X$ on it is \eqref{I} for $B$. So this set contains a periodic orbit in the interior.

\emph{Equal diagonal entries.} The diagonal entries of the copies are lower than the others by $\delta(1-1/q)$. We add this constant to the columns of the copies. Then the diagonal is constant. The ESS stays, because all payoffs change by the same amount and the form \eqref{ess} does not change. The set $y_1=\dots=y_q$ is still invariant, and the dynamics of $X$ on it changes by a perturbation of size $O(\delta)$ in the $C^1$ norm. The hyperbolic periodic orbit persists for small $\delta$.

The parameters are chosen in this order: first $\nu$ (for $r=4$) with $\Lambda>0$, then $\eps$, then $\delta$. If $f''(v)>0$ for some $v$, the case $r=4$ gives all $n\ge4$. Otherwise $f''(v)<0$ for some $v$, and $r=3$ gives all $n\ge3$. This proves Theorem \ref{thm:four}. \qed

\paragraph{Affine $f$.} If $f(u)=\alpha+\gamma u$ with $\gamma>0$, then along \eqref{I} $H'=\gamma\sum_i(x_i-p_i)(Ax)_i=\gamma(x-p)\tp A(x-p)$, because $Ap$ is a multiple of $\1$. This is negative for $x\ne p$, and $H$ tends to infinity at the boundary. So every interior ESS is globally stable.

\section{Proof of Theorem \ref{thm:diag}}\label{sec:diag}

\paragraph{Volume.} In the interior use the coordinates $y_i=\ln(x_i/x_n)$, $i<n$. Then $y_i'=f(a_i)-f(a_n)$ and $\partial x_k/\partial y_i=x_k(\delta_{ki}-x_i)$ for $k\le n$, $i<n$, where $\delta_{ki}$ is $1$ for $k=i$ and $0$ otherwise. This gives $\partial a_j/\partial y_i=x_i(a_{ji}-a_j)$. The divergence in these coordinates is
\begin{align}
\divv&=\sum_{i<n}x_if'(a_i)(a_{ii}-a_i)-f'(a_n)\sum_{i<n}x_i(a_{ni}-a_n)\notag\\
&=\sum_{i=1}^nx_if'(a_i)(a_{ii}-a_i),\label{div}
\end{align}
because $\sum_{i<n}x_i(a_{ni}-a_n)=(a_n-x_na_{nn})-(1-x_n)a_n=-x_n(a_{nn}-a_n)$. This holds for every $n$.

Let $a_{ii}=d$ for all $i$. Since $f'$ is nondecreasing, $f'(a)(d-a)\le f'(d)(d-a)$ for every $a$. So
\[ \divv\le f'(d)\,(d-x\cdot Ax). \]
By \eqref{ess} the function $x\cdot Ax$ is strictly concave on the simplex, and it equals $d$ at the vertices. So $x\cdot Ax>d$ and $\divv<0$ in the interior. For $n=3$ the coordinates $y$ range over the plane, and Green's theorem excludes periodic orbits in the interior.

\paragraph{Boundary.} Let $V=\prod_ix_i^{p_i}$. Then $V'=V\psi$ with $\psi(x)=\sum_ip_if(a_i)-\sum_ix_if(a_i)$. Let $q$ be a rest point on the boundary. Since $f$ is injective, all $(Aq)_i$ with $q_i>0$ are equal, and their value is $q\cdot Aq$. By Jensen's inequality
\[ \psi(q)=\sum_ip_if((Aq)_i)-f(q\cdot Aq)\ge f(p\cdot Aq)-f(q\cdot Aq)>0 . \]
The last step uses $p\cdot Aq>q\cdot Aq$, which follows from $(q-p)\tp A(q-p)<0$ and $(q-p)\cdot Ap=0$.

Let $n=3$. On an edge, the payoff difference of its two strategies is an affine function of the position. Its slope is the value of the form \eqref{ess} at the difference of two unit vectors, so it is not $0$. Hence there are finitely many rest points on the boundary, and every boundary orbit converges to one of them. Along each boundary orbit the time average of $\psi$ therefore has a positive limit. By the average Lyapunov function theorem \cite{hutson} the boundary is a repeller, and the omega-limit sets of interior orbits are compact subsets of the interior.

\paragraph{Conclusion.} At an interior rest point $x$ all payoffs are equal. With $z=x-p$ this gives $z\cdot Ax=0$ and $z\cdot Ap=0$, so $z\tp Az=0$ and $x=p$ by \eqref{ess}. So $p$ is the only interior rest point. It is asymptotically stable, since $H'=\sum_iz_if(a_i)=f'(v)\,z\tp Az+o(|z|^2)$ along \eqref{I}, where $v$ is the common payoff at $p$, and $H$ has a strict local minimum at $p$.

Let $O$ be the omega-limit set of an interior orbit. If $p\in O$, the orbit converges to $p$. If not, $O$ is a compact subset of the interior without rest points. By the Poincar\'e-Bendixson theorem it is a periodic orbit, which is excluded. \qed

\section{Proof of Theorem \ref{thm:three}}\label{sec:three}

\paragraph{If.} For affine $f$ see the end of Section \ref{sec:four}. Let $f(u)=\alpha+\gamma e^{ku}$ with $\gamma,k>0$. Adding a constant $c_j$ to column $j$ of $A$, for each $j$, changes $a_i$ into $a_i+c\cdot x$ and multiplies every $f(a_i)-\alpha$ by $e^{kc\cdot x}$. The constant $\alpha$ cancels in \eqref{I}. So only the speed changes, and the ESS stays an ESS. With $c_j=-a_{jj}$ the diagonal becomes $0$. As $f$ is convex, Theorem \ref{thm:diag} applies.

\paragraph{Only if.} If $f''(v)<0$ for some $v$, the game with three strategies in Section \ref{sec:four} has an interior ESS and a periodic orbit in the interior, so the ESS is not globally stable.

Let $f''\ge0$. If $\beta'=(\ln f')''$ vanishes identically, then $f'(u)=Ce^{ku}$ with $C>0$, and $k\ge0$ because $f''\ge0$. So $f$ is affine or of the stated form. Otherwise take $v$ with $\beta'(v)\ne0$, and let $p=(\frac12,\frac14,\frac14)$,
\begin{equation}\label{K3}
K=\begin{pmatrix}0&1&-1\\-1&0&2\\1&-2&0\end{pmatrix},\qquad U=\bigl(1,\,-1+i\sqrt2,\,-1-i\sqrt2\bigr).
\end{equation}
Then $Kp=0$, $p\tp K=0$ and $\sum_jp_jU_j=\sum_jp_jU_j^2=0$, so the real and imaginary parts of $U$ are in $\1^\perp$, orthogonal and of equal norm. Also $PU=\frac14(2,\,-1+i\sqrt2,\,-1-i\sqrt2)$ and
\[ TU=KPU=\Bigl(\frac i{\sqrt2},\ -1-\frac i{\sqrt2},\ 1-\frac i{\sqrt2}\Bigr)=\frac i{\sqrt2}\,U, \]
so $\om=1/\sqrt2$. Since $|U|^2=(1,3,3)$ and $(-1\pm i\sqrt2)^3=5\pm i\sqrt2$,
\[ N=2,\qquad \chi=\sum_jp_jU_j|U_j|^2=-1,\qquad \sum_jp_jU_j^3=3,\qquad |w_+|^2=\tfrac12,\qquad |w_-|^2=\tfrac92 . \]
For a real number $L$ let $c_\eps=c=-L(1,-1,-1)$. Then $c\cdot p=0$ and
\[ \sigma=\sum_jc_jp_jU_j=-L\Bigl(\frac12-\frac{-1+i\sqrt2}4-\frac{-1-i\sqrt2}4\Bigr)=-L . \]
So \eqref{M} becomes
\[ \Lambda=\om^2\Bigl(-\frac\beta4+\frac{\beta'L}{16}\Bigr), \]
which is positive if $L\beta'>4\beta$. Such an $L$ exists because $\beta'\ne0$. Lemma \ref{lem:A} gives an interior ESS and a periodic orbit in the interior. \qed

\begin{example}\label{ex:three}
Let $f(u)=u+e^u$, which is convex, and $v=0$. Then $f'(0)=2$, $f''(0)=f'''(0)=1$, so $\beta=\frac12$ and $\beta'=\frac12-\frac14=\frac14$, and the condition is $L>8$. For any fixed $L>8$ and all small $\eps>0$ the matrix
\[ A=\begin{pmatrix}0&1&-1\\-1&0&2\\1&-2&0\end{pmatrix}-L\begin{pmatrix}1&-1&-1\\1&-1&-1\\1&-1&-1\end{pmatrix}-\eps\begin{pmatrix}1&-1&-1\\-1&3&-1\\-1&-1&3\end{pmatrix} \]
has the interior ESS $p=(\frac12,\frac14,\frac14)$, which is not globally stable for \eqref{I}.
\end{example}

\section{A computed example with five strategies}\label{sec:five}

The statements in this section are results of computations. They are not proved, and no theorem depends on them. The game is far from the limit used in the proof of Theorem \ref{thm:four}.

Let $f(u)=e^{u/5}$, and let $A$ be the circulant matrix with first row $(-1,10,20,-20,-10)$. Then $A+A\tp=-2I$, so $p=(\frac15,\dots,\frac15)$ is an interior ESS. In the computation a start near $p$ converges to $p$, while starts farther away settle on an oscillation in which every strategy keeps a share of at least $0.07$. The script \texttt{sim/tube5.py} encloses the oscillation in an invariant tube that does not contain $p$, with error bounds for the arithmetic. It relies on the accuracy of the library functions for exponentials, sines, cosines and eigenvalues.

\section{Scope and open questions}

The proofs are not formalized. The Andronov-Hopf theorem, the centre manifold theorem, the average Lyapunov function theorem and the Poincar\'e-Bendixson theorem are used as known. The periodic orbits of Theorem \ref{thm:four} are small and unstable, and the games are near the boundary of the ESS condition. Less smooth $f$ is not covered by Theorems \ref{thm:four} and \ref{thm:three}. Conditions on $A$ and $f$ that restore global stability for $n\ge4$ are open.

The folder \texttt{laif/imitation-dynamics-ess} of the repository \url{https://github.com/ssenge/LAIF} contains scripts that compute the coefficient \eqref{M} a second way, compare it with integrated orbits, and compute the example with $n=5$.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}